\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=24mm,right=24mm,top=25mm,bottom=23mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,graphicx,xcolor,fancyhdr,titlesec}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{132D44}
\definecolor{sea}{HTML}{076D6B}
\definecolor{mute}{HTML}{465D71}
\definecolor{pale}{HTML}{ECF5F4}
\usepackage[unicode,colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Optimal spectral tests for absolutely symmetric PPT states: a counterexample and asymptotic complexity},pdfauthor={Mingzhe Sheng},bookmarksnumbered=false,hypertexnames=false}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height 0.6pt\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{7pt}{8pt}
\newcommand{\lead}[1]{\par\textbf{\color{sea}#1}\enspace}

\newcommand{\refentry}[2]{\par\hangindent=5.1em\hangafter=1\makebox[5.1em][l]{\bfseries\color{sea}#1}#2\par}
\newcommand{\blk}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}\endgroup\par}
\usepackage{microtype,booktabs,tabularx}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
{\color{ink}\bfseries\fontsize{18.5}{23}\selectfont Optimal spectral tests for absolutely symmetric PPT states\par}
{\large\color{sea}A counterexample and asymptotic complexity\par}
\medskip
{\large\bfseries Mingzhe Sheng\par}
{\small\color{mute}20 December 2026 \enspace$\cdot$\enspace Primarily AI-generated preprint\par}
\medskip
\lead{Abstract.} We study absolute positivity under partial transpose after compression to the two-particle symmetric subspace. For local dimension $d$, let $N_d$ be the minimum number of symmetric matricizations of the ordered spectrum whose positive semidefiniteness characterizes this property. A rational spectrum refutes the four-matrix conjecture of Champagne, Johnston, MacDonald and Pipes. We prove $N_4=8$ and $N_5=93$ and provide integer certificates of necessity. In all dimensions the minimum list is unique up to simultaneous row and column permutations, and $\log N_d=2d\log d+O(d)$. The lower bound comes from constructing spectra that fail exactly one test class. On ordered spectra, even arbitrary direct affine Hermitian semidefinite tests require total matrix order at least $dN_d$, which is attained. We also give sharp degree bounds for polynomial sign tests on density matrices and an explicit semidefinite representation with auxiliary variables.

\lead{The spectral question.} A mixed state of two identical bosons with local dimension $d$ has $D=d(d+1)/2$ spectral weights. A unitary change of eigenbasis within the symmetric subspace preserves these weights. We ask whether the partial transpose, compressed back to that subspace, stays positive semidefinite for every such change. Throughout, PPT refers to this compressed condition. No equivalence with absolute symmetric separability is assumed.

\blk{\textbf{\color{ink}What the list size measures}\par
\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Local dimension & Candidates in [CJMP] & Minimum list & Direct total order\\
\midrule
Four & 26 & 8 & 32\\
Five & 330 & 93 & 465\\
\bottomrule
\end{tabular*}
\smallskip
{\small The input here is the ordered spectrum. The last column permits arbitrary affine Hermitian pencils without auxiliary variables. These sizes measure the full description. The cost of executing one branch of an algorithm is a separate question.\par}}

\lead{Guide to the proofs.} Parts I and II give the counterexample and the complete four-dimensional classification. Part III proves general theorems on test families, including lower bounds for direct descriptions. Part IV settles dimension five. Its list-size proof uses only the definition of the tests. The total-order conclusion also uses Theorem A in Part III. The final section describes the eight verification programs and their data. Section numbers restart in each part.

{\small\color{mute}\textbf{Provenance.} The submitting contributor directed the project and requested successive rounds of review and revision. OpenAI Codex agents developed the mathematical arguments, wrote the manuscript and carried out internal reviews. Python scripts verify finite computations and integer certificates. No formal verification or external peer review is claimed.\par}
\newcommand{\division}[3]{\clearpage\setcounter{section}{0}\phantomsection\addcontentsline{toc}{part}{#1. #2}\fancyhead[L]{\footnotesize\sffamily\color{mute}#3}
{\sffamily\bfseries\color{sea}#1\par}\smallskip{\Large\bfseries\color{ink}#2\par}\medskip}
\division{Part I}{Sufficiency in dimension four}{FOUR DIMENSIONS / SUFFICIENCY}
\subsection*{Question and result}

Champagne, Johnston, MacDonald and Pipes, \href{https://arxiv.org/pdf/2108.10405}{Spectral properties of symmetric quantum states and symmetric entanglement witnesses}, \emph{Linear Algebra and its Applications} \textbf{649} (2022), 273--300, \href{https://www.sciencedirect.com/science/article/pii/S0024379522001914}{publisher record}, propose a four-matrix criterion in Conjecture 1, p. 14 of arXiv v1. We refute it by an exact full-rank rational example. We prove that the eight rows labeled 0, 1, 2, 3, 4, 5, 6 and 8 in Section 2 are sufficient, down from the 26 orderings discussed on p. 13. The complementary lower-bound certificates in Part II prove minimality among fixed lists of symmetric matricizations.

Use the definition in that paper. For a density operator $\rho$ supported on $S=\mathrm{Sym}^2(\mathbb C^4)$, every unitary $U$ on $S$ must give a positive semidefinite compression to $S$ of the partial transpose of $U\rho U^*$. Write $\lambda_1\ge\cdots\ge\lambda_{10}\ge0$ for its eigenvalues on $S$. A symmetric matricization assigns the ten values to the ten upper triangular positions, doubles the diagonal and reflects across the diagonal. By Theorem 1 of the cited paper (p. 9), absolute symmetric PPT is equivalent to positive semidefiniteness of \textbf{every} such matrix.

\section{Counterexample}

Take any density operator on $S$ with spectrum
\[
(46,46,46,46,32,32,32,31,31,27)/369.
\]
Throughout this section all matrices are scaled by 369. The first two matrices of Conjecture 1 coincide with $F$, the last two with $G$.
\[
 F=\begin{pmatrix}
54&46&46&46\\46&92&32&32\\46&32&64&31\\46&32&31&62
\end{pmatrix},
\quad G=\begin{pmatrix}
54&32&46&46\\32&64&46&46\\46&46&64&31\\46&46&31&62
\end{pmatrix}.
\]
Their successive leading principal minors are $(54,2852,67984,1245148)$ and $(54,2432,41384,128)$, respectively. Both are positive definite by Sylvester's criterion.

Exchange the weights at positions $(1,2)$ and $(3,4)$ in $G$, including their symmetric copies. This gives another allowed matricization
\[
 H=\begin{pmatrix}
54&31&46&46\\31&64&46&46\\46&46&64&32\\46&46&32&62
\end{pmatrix}.
\]
Its determinant is $-1472$. More directly, $x=(-18,-12,14,15)^T$ gives $x^THx=-2$. This proves that the four proposed tests are insufficient. The strict inequalities persist on a relatively open set in the ordered spectrum simplex, including spectra without degeneracy.

One can also check the failure directly from the definition. Put eigenvalue $H_{ii}/738$ on $|ii\rangle$ and $H_{ij}/369$ on $(|ij\rangle+|ji\rangle)/\sqrt{2}$ for $i<j$. These ten orthonormal vectors define a state on $S$ with the displayed spectrum. On the symmetric vector $\sum_i x_i|ii\rangle$ its partial transpose has expectation $x^THx/738=-1/369$ even before normalizing the vector. Thus the identity unitary suffices for this state.

\textbf{How the example was found.} Restrict to spectra $(t,t,t,t,p,p,p,q,q,a)$ before normalization. The two-by-two cross blocks of $G,H$ are constant. Their determinants become
\[
(4ap-p^2)(4pq-q^2)-4apt^2,\qquad
(4ap-q^2)(4pq-p^2)-4q(a+p-q)t^2.
\]
Choosing the largest integer $t$ below the first positive root for each small triple $(p,q,a)$ and checking the other signs produces the example. This construction explains why the boundary is worth probing. The verification needs no search.

\section{A reduced test}

Use the following shorthand. A row consists of the ten indices of the weights, in the upper-triangular order $11,12,13,14,22,23,24,33,34,44$ before doubling diagonal entries. Labels are retained for cross-reference. The first twelve rows constitute an intermediate test. The final two are auxiliary.

\begin{center}\small\renewcommand{\arraystretch}{1.13}
{\begin{tabular}{@{}ccccccccccc@{}}\toprule
\textbf{Label} & \textbf{11} & \textbf{12} & \textbf{13} & \textbf{14} & \textbf{22} & \textbf{23} & \textbf{24} & \textbf{33} & \textbf{34} & \textbf{44}\\\midrule
0 & 10 & 1 & 2 & 3 & 9 & 8 & 6 & 7 & 5 & 4\\
1 & 10 & 1 & 2 & 3 & 9 & 8 & 7 & 6 & 5 & 4\\
2 & 10 & 1 & 2 & 6 & 9 & 8 & 3 & 7 & 4 & 5\\
3 & 10 & 1 & 2 & 7 & 9 & 8 & 3 & 6 & 4 & 5\\
4 & 10 & 1 & 2 & 8 & 9 & 7 & 3 & 6 & 4 & 5\\
5 & 10 & 1 & 2 & 9 & 8 & 7 & 3 & 6 & 4 & 5\\
6 & 10 & 1 & 8 & 2 & 9 & 3 & 7 & 6 & 4 & 5\\
7 & 10 & 1 & 8 & 3 & 9 & 2 & 6 & 7 & 4 & 5\\
8 & 10 & 1 & 8 & 3 & 9 & 2 & 7 & 6 & 4 & 5\\
11 & 10 & 1 & 9 & 2 & 8 & 3 & 6 & 7 & 4 & 5\\
12 & 10 & 1 & 9 & 2 & 8 & 3 & 7 & 6 & 4 & 5\\
13 & 10 & 1 & 9 & 3 & 8 & 2 & 6 & 7 & 4 & 5\\
17 & 10 & 9 & 1 & 2 & 8 & 3 & 4 & 7 & 6 & 5\\
18 & 10 & 9 & 1 & 3 & 8 & 2 & 4 & 7 & 6 & 5\\\bottomrule
\end{tabular}}\end{center}

Write $M_j$ for row $j$ and $D_j=\det M_j$. Rows 0 through 3 are exactly the proposed four up to permutations of coordinates. Row 4 gives $H$ after permutation for our example.

\subsection*{Reduction to fourteen rows}

If any matricization fails, there is a real vector with negative quadratic form. We may perturb it to ensure the ten products $x_i x_j$, $i\le j$, are distinct and nonzero. Rearrangement minimizes the form by assigning the largest weight to the smallest product and so on, since every product occurs with the same overall factor of two. Write the magnitudes in decreasing order $a>b>c>d>0$, relabeling coordinates.

In the case of a singleton sign we can put that sign on $a$. Indeed, if it is on a smaller magnitude $u$, flip the signs at $a$ and $u$. For either remaining magnitude $v$, the two products $-uv,av$ are replaced as a multiset by $-av,uv$. Both decrease when paired in increasing order. All other products are unchanged. Thus the minimized form stays negative. The negative products now have forced order and the positive products only require comparing $bd$ and $c^2$. This gives rows 0 and 1. Equal signs throughout cannot give a negative form.

The remaining case has two coordinates of either sign. Write the pairs of magnitudes sharing a sign as follows.

\par\noindent\textcolor{sea}{\textbullet}\enspace $(a,d),(b,c)$. The negative order is forced. Insert $ad$ into the increasing list $d^2,c^2,bc,b^2,a^2$ between $d^2$ and $a^2$. The four choices give rows 2--5.
\par\noindent\textcolor{sea}{\textbullet}\enspace $(a,c),(b,d)$. The negative order depends on $ad$ versus $bc$. Positive order depends on $ac$ versus $b^2$ and $bd$ versus $c^2$. Indeed, $ad>bc$ is equivalent to $a/b>c/d$. The other two comparisons are $a/b>b/c$ and $b/c>c/d$, respectively. Hence at most the six linear orders of $a/b,b/c,c/d$ occur. They give rows 6, 7, 8, 11, 12, 13.
\par\noindent\textcolor{sea}{\textbullet}\enspace $(a,b),(c,d)$. The positive order is forced. The negative order depends on $ad$ versus $bc$. These are rows 17 and 18.

\subsection*{Eliminating rows 17 and 18}

Set $T=\lambda_1,\ U=\lambda_4,\ L=\lambda_5,\ Q=\lambda_6,\ P=\lambda_9,\ R=\lambda_{10}$. Direct expansion gives
\[
 D_{17}-D_{11}=4(\lambda_7-\lambda_8) f(\lambda_2),\qquad
 D_{18}-D_{13}=4(\lambda_7-\lambda_8) f(\lambda_3),
\]
where
\[
 f(s)=L(T^2-P^2)-R(U^2-Q^2)-s(TQ-UP).
\]
As $L\ge Q$, $R\le P$, $s\le T$, and $TQ\ge UP$, we have
\[
 f(s)\ge Q(T^2-P^2)-P(U^2-Q^2)-T(TQ-UP)
 = P[Q(Q-P)+U(T-U)]\ge0.
\]

For clarity, determinant comparison here does suffice. If all twelve retained tests pass but some auxiliary test fails, add $t$ to every spectral weight. This adds $t(I+\mathbf1\mathbf1^T)$ to each matrix, a positive definite increment for $t>0$. The failing matrix is singular for some $t>0$ by continuity and eventual positive definiteness. Both comparator matrices are then positive definite. The inequalities still hold at these ordered nonnegative weights, contradicting singularity. No trace constraint is needed for this homogeneous comparison. This proves the twelve-test reduction.

\section{From twelve to eight}

We claim that the rows
\[
\mathcal S=\{0,1,2,3,4,5,6,8\}
\]
suffice. Suppose otherwise. Add a small positive constant to every weight, then perturb slightly to obtain strictly decreasing positive weights for which all eight tests are positive definite and at least one matricization still fails. This is possible by openness since the first operation adds a positive definite multiple of $I+\mathbf1\mathbf1^T$. Homogeneity allows us to omit trace normalization.

Now increase every weight by the same amount until \textbf{all} matricizations are positive semidefinite for the first time. Existence follows from finiteness and eventual positive definiteness. At this boundary at least one matrix is singular. The eight retained tests are still positive definite, and $D_{17},D_{18}>0$ by the strict determinant inequalities above. Write the boundary spectrum as
\[
(t,u,v,w,e,f,g,h,i,j)=(\lambda_1,\ldots,\lambda_{10}),
\qquad t>u>v>w>e>f>g>h>i>j>0.
\]

\textbf{Strict order at the boundary.} For a nonzero real null vector $X$ of any singular matricization, the ten products $X_r X_s$, $r\le s$, must be distinct. Indeed, exchanging the weights on any two equal products leaves the quadratic value zero. The new matrix is positive semidefinite, so it too annihilates $X$. If $X_r=0$, exchange the weights on $(r,r)$ and $(r,s)$ where $X_s\ne0$. This changes the $r$-th component of the matrix-vector product, a contradiction. With no zero coordinates, any two distinct positions involve different sets of indices. In a row belonging to exactly one of those sets, an exchange changes the matrix-vector product by a nonzero amount, again impossible.

Hence the weights occur in the unique minimizing order of the products, since any inversion would give a negative quadratic value after exchange. Order the magnitudes $a>b>c>d>0$. The singleton sign, if present, must occur at $a$ by the strictly decreasing exchange in Section 2. Thus the fourteen-row classification applies to every singular matrix up to permutation. Its label must belong to $\{7,11,12,13\}$.

\textbf{A common estimate.} In these four cases the vector is $X=(a,-b,c,-d)^T$ up to overall sign. Write the matrix as
\[
M=\begin{pmatrix}
2j&t&k&r\\
t&2l&s&q\\
k&s&2p&w\\
r&q&w&2e
\end{pmatrix}.
\]
The pairs $(r,s)$ equal $(v,u)$ for labels 7 and 13, and $(u,v)$ for 11 and 12. In every case $p>l$, $k>j$, and $q<e$. Subtract the third kernel equation from the first, then the fourth from the second, to obtain
\[
(2j-k)a=(2p-k)c+(t-s)b+(r-w)d,\qquad
(2l-q)b=(2e-q)d+(t-r)a+(s-w)c.
\]
Both right sides are positive since $p>k$ and $e>q$. Thus
\[
\frac ac > \frac{2p-k}{k},\qquad
\frac bd > \frac q{2l-q}.
\]
If $2p-k\ge q$ the first lower bound is at least $q/k$. Otherwise $2l-q<k$ and the second is greater than $q/k$. Consequently
\[
\max\{a/c,b/d\}>q/k.
\]

\textbf{Exchange of cross terms.} Set $R=\max\{a/b,c/d\}$. For labels 7 and 13 we have $ad<bc$ and $bd<c^2$, whence $R=c/d>b/c$. For 11 and 12 we have $ad>bc$ and $ac>b^2$, whence $R=a/b>b/c$. Therefore $R^2\ge\max\{a/c,b/d\}$ and, since $u>v>q>k$,
\[
R>\sqrt{q/k}\ge \frac{2q}{q+k}\ge \frac{v+q}{u+k}.
\]

In both cases evaluate a new matricization at $Y=(a,-b,-c,d)^T$. Only permute the four weights in the cross block on rows 1, 2 and columns 3, 4, with their reflected copies.

\par\noindent\textcolor{sea}{\textbullet}\enspace For 7 and 13, exchange the two rows of the cross block. Since $(r,s)=(v,u)$, the old quadratic value minus the new one is $2(a-b)[(u+k)c-(v+q)d]>0$.
\par\noindent\textcolor{sea}{\textbullet}\enspace For 11 and 12, exchange the two columns of the cross block. Since $(r,s)=(u,v)$, the corresponding difference is $2(c-d)[(u+k)a-(v+q)b]>0$.

The original value is zero. A negative value in the new test contradicts positive semidefiniteness of every matricization at the boundary. This proves sufficiency. Together with the eight necessity certificates in Part II, the minimum is exactly eight within the class of fixed lists of symmetric matricizations.

\subsection*{Reproducibility}

Run \texttt{python verify.py} with a standard Python 3 interpreter for exact arithmetic checks of the counterexample, determinant identities, row enumeration and cross-block exchanges. The theoretical reasoning above controls all real vectors, independently of the verification code.

\division{Part II}{Necessity in dimension four}{FOUR DIMENSIONS / NECESSITY}
This part gives two lower-bound arguments. The first is independent of the reduction in Part I. The second needs just eight small integer spectra and the strict case of that reduction.

\subsection*{Scope}

Use the symmetric matricizations in \href{https://arxiv.org/pdf/2108.10405\#page=14}{Champagne, Johnston, MacDonald and Pipes, Theorem 1 and \S{}4} for a state on the symmetric subspace of $\mathbb C^4\otimes\mathbb C^4$. The ten eigenvalues are in decreasing order. A test permutes them into the upper triangle of a real symmetric $4\times4$ matrix and doubles its diagonal. The decision rule asks whether every matrix in a \textbf{fixed list} is positive semidefinite. Simultaneous permutation of rows and columns leaves a test unchanged up to equivalence.

\textbf{Proposition.} Any such list characterizing absolute symmetric PPT for every spectrum contains each of the eight inequivalent tests in the table below. In particular, even choosing the best seven fixed matricizations cannot suffice. In conjunction with Part I this proves optimality. This is a statement about this class of tests only. It gives no lower bound on arbitrary algorithms.

\section{Direct witnesses against all competing lists}

Read a code in row-major upper-triangular order $11,12,13,14,22,23,24,33,34,44$, using A for index 10. For each row let $s$ denote the nine displayed entries. The witness spectrum is proportional to
\[
 (B s_1,\ldots,B s_9,A-1).
\]
Divide by the sum for trace one. Here $A,B$ in the last two columns are integer parameters, distinct from the code symbol A.

\begin{center}\small\renewcommand{\arraystretch}{1.13}
\resizebox{\linewidth}{!}{\begin{tabular}{@{}llrr@{}}\toprule
\textbf{Code} & \textbf{$s$} & \textbf{$A$} & \textbf{$B$}\\\midrule
A123986754 & 100,99,97,96,91,88,72,71,70 & 166942655 & 3531016\\
A123987654 & 101,100,99,98,97,96,84,83,58 & 185179760 & 3842880\\
A126983745 & 101,100,82,79,78,75,61,60,59 & 104052491 & 1809540\\
A127983645 & 100,97,96,95,91,87,73,61,58 & 155236023 & 2916844\\
A128973645 & 201,199,198,197,139,138,137,133,131 & 1109482752 & 9168672\\
A129873645 & 799,798,797,796,550,548,547,546,543 & 276326190679 & 586668584\\
A182937645 & 1199,1193,1192,1134,829,828,827,760,759 & 1435164447052 & 1926383264\\
A183927645 & 798,797,795,791,563,562,561,507,505 & 284120592516 & 569379572\\\bottomrule
\end{tabular}}\end{center}

\subsection*{Proof and finite verification}

Each displayed test uses index 10 only at position 11. Thus its determinant at $(s_1,\ldots,s_9,t)$ is affine in $t$, here $Bt-A$, as computed by evaluation at zero and one. At the indicated integer spectrum the determinant is exactly $-B^4<0$. The spectrum is strictly decreasing and positive. By Theorem 1 of the cited paper the state fails absolute symmetric PPT.

For this spectrum every other inequivalent test is \textbf{positive definite}. The reproducible check in \texttt{minimality.py} is as follows.

\par\noindent\textbf{1.}\enspace Choose any four diagonal indices, put them in decreasing index order, and double their values. Strict ordering makes this a unique representative under coordinate permutations. Permute the six remaining indices freely into the off-diagonal slots. This visits $\binom{10}{4}6!=151200$ representatives.
\par\noindent\textbf{2.}\enspace For each matrix compute the four leading principal minors using integer arithmetic. For the fourth, with leading block $D$ of size three, last column $(v,j)$, use $j\det D-v^\top\operatorname{adj}(D)v$. The identity holds even when $D$ is singular.
\par\noindent\textbf{3.}\enspace For each of the eight rows exactly one representative fails strict positivity of all four minors. Its code is the one listed and its determinant is negative. The remaining 151199 are positive definite by Sylvester's criterion.

Thus omitting any listed class admits its witness regardless of which other tests are retained. The eight classes are distinct, proving the proposition.

Run \texttt{python minimality.py} with a standard Python 3 interpreter and assertions enabled. The script derives both parameters from each seed. Each line of results reports the code, number examined, number failing strict positivity, and the exceptional code and minors. In total this checks 1,209,600 matrices. Floating-point optimization was used to locate candidate spectra only.

\section{Small witnesses with a short proof using the upper bound}

For each of the same nine-entry seeds $s$, append the value $v$ below, without scaling. The next column is the determinant of the indicated test on $(s,v)$. The final four columns are the componentwise minima of the leading principal minors over the other seven retained tests. All these computations involve only eight matrices per spectrum. Labels refer to Part I.

\begin{center}\small\renewcommand{\arraystretch}{1.13}
{\begin{tabular}{@{}ccccccc@{}}\toprule
\textbf{Label} & \textbf{$v$} & \textbf{Determinant} & \textbf{Min 1} & \textbf{Min 2} & \textbf{Min 3} & \textbf{Min 4}\\\midrule
0 & 47 & $-984903$ & 94 & 3160 & 14846 & 1328909\\
1 & 48 & $-721520$ & 96 & 935 & 12336 & 502672\\
2 & 57 & $-908711$ & 114 & 3251 & 18222 & 1169169\\
3 & 53 & $-643291$ & 106 & 2296 & 32746 & 515797\\
4 & 121 & $-73440$ & 242 & 23003 & 2286356 & 57760\\
5 & 471 & $-5287615$ & 942 & 384611 & 144631402 & 5521400\\
6 & 745 & $-8915372$ & 1490 & 824219 & 516360884 & 6754600\\
8 & 499 & $-186088$ & 998 & 371176 & 163273564 & 2463816\\\bottomrule
\end{tabular}}\end{center}

The table immediately proves irredundancy within the eight. To rule out replacing one by a different test, use the stronger boundary conclusion of Section 3 of Part I. For \textbf{any} strictly decreasing positive spectrum at which all matricizations are positive semidefinite, every singular matricization is equivalent to one of the eight. Indeed the product-order argument uses only strict weights, singularity and simultaneous semidefiniteness. The strict determinant inequalities and the cross-block exchanges exclude all other orders without using definiteness of the eight.

Starting at each small witness, increase every eigenvalue by the same amount until all tests first pass. The seven other retained tests stay positive definite and the ordering remains strict. Hence all singular tests at that point are equivalent to the designated one. Decrease the common shift by a sufficiently small positive amount. Finiteness and openness preserve positive definiteness of all other classes, while the designated class again fails by evaluation on a null vector. Normalizing the resulting spectrum preserves every sign. This supplies the required eight exclusive witnesses without exhaustive enumeration. A second verification of the small table by permutation expansion is provided in \texttt{small\_check.py}.

\division{Part III}{General dimension and direct descriptions}{GENERAL DIMENSION}
\section{Problem and results}

Let $d\ge2$, $D=\binom{d+1}2$. We use the absolute symmetric PPT criterion of Champagne, Johnston, MacDonald and Pipes, \href{https://arxiv.org/pdf/2108.10405\#page=9}{Theorem 1}, for states on $\mathrm{Sym}^2(\mathbb C^d)$. Let $\lambda$ be the $D$ nonnegative eigenvalues. Place them in a symmetric $d\times d$ array by a bijection $\pi$ of the upper triangular positions to the indices, reflect, then double the diagonal. Denote the resulting matrix by $M_\pi(\lambda)$. A state passes exactly when \textbf{every} $M_\pi$ is positive semidefinite. We count tests up to simultaneous row and column permutation, giving $K_d=D!/d!$ classes before exploiting sorted input. We may work homogeneously or normalize the trace to one.

For ordered input $\lambda_1\ge\cdots\ge\lambda_D\ge0$ let $N_d$ be the smallest number of classes that suffice in a fixed list. A \textbf{direct} matrix description tests positive semidefiniteness of finitely many affine Hermitian pencils in the input coordinates, with no auxiliary variables. Its size is the sum of their orders. The domain restrictions are given.

\textbf{Theorem A.} The minimum fixed list is unique as a set of classes. For ordered spectra the minimum size of any direct matrix description is exactly $dN_d$. In particular, $N_4=8$ and the minimum size is \textbf{32}, even allowing arbitrary affine Hermitian pencils.

\textbf{Theorem B.} With $p=d-2\ge3$ and $m=\binom D2$,
\[
 \frac{1}{p!}\prod_{j=1}^{p-1}\left(1+\frac{j^3+j}{2}\right)
 \ \le\ N_d\ \le\
 \frac{2^{d-1}}{d!}\sum_{r=0}^{d-1}\binom mr .
\]
Consequently $\log N_d=2d\log d+O(d)$. The original \href{https://arxiv.org/pdf/2108.10405\#page=20}{question \S{}6(d)} asks for an explicit description of a minimum set. We give the existential exposure criterion, the leading logarithmic growth and exact lists in dimensions four and five. A general explicit enumeration free of a witness search remains open here.

\textbf{Theorem C.} For unsorted spectra the exact minimum size of a direct matrix description is $dK_d$. For a Hermitian density matrix supplied in matrix entries, any direct matrix description has size at least $dK_d$. More strongly, in any finite Boolean test using signs of real polynomials in the matrix entries, some polynomial must have degree at least $dK_d$, and this maximum degree is attainable. In contrast, a semidefinite description with existential auxiliary variables uses total size at most
\[
 dN_d+2D^2-3D-1
\]
on this input domain. We give no lower bound of comparable scale for arbitrary descriptions with auxiliary variables.

The direct size lower bounds also hold when an arbitrary finite Boolean combination of the matrix tests is allowed, counting all distinct tests in the full expression. The large lower bounds concern direct descriptions or polynomial signs. They are not time lower bounds for algorithms using eigenvalue routines, optimization or arbitrary intermediate computations.

\section{Which classes are indispensable?}

Write $Q=I+\mathbf1\mathbf1^T$ so $M_\pi(\lambda+t\mathbf1)=M_\pi(\lambda)+tQ$. Call a class \textbf{exposed} if at some strictly decreasing positive spectrum it fails positive semidefiniteness and all other inequivalent classes are positive definite. A strict witness can always be approximated by a rational one. The point $\mathbf1$ and its sufficiently small perturbations pass strictly.

Put $p_\pi=\det M_\pi$. Each is irreducible over $\mathbb C$. For an elementary proof of the generic symmetric determinant, expand with respect to the last diagonal variable. Its coefficient is the smaller symmetric determinant, irreducible by induction starting at size one. The coefficient does not divide the constant term, as seen by taking that smaller block to be $\operatorname{diag}(0,1,\ldots,1)$ and its bordering column to be the first coordinate vector. Hence the linear polynomial is primitive and irreducible. Rescaling the diagonal and renaming variables preserve this property. Two determinants are proportional only for equivalent classes. The variables of individual degree one identify the diagonal positions. For each off-diagonal variable the monomial consisting of its square times the $d-2$ other diagonal variables identifies the two missing endpoints. Every such monomial has nonzero coefficient. This recovers the whole array up to permutation.

Take linear coordinates $(z,t)$ with $t$ translating all entries by the same amount and $z$ the consecutive gaps. Each determinant has degree $d$ in $t$ and nonzero constant leading coefficient $\det Q$. Over $\mathbb C(z)$ the polynomials remain irreducible and pairwise coprime by primitivity. Their discriminants and pairwise resultants are nonzero polynomials in $z$. Thus on a dense open set of real gap vectors all the roots in $t$ are simple and no inequivalent classes share a root. The real-root property also follows by conjugating by $Q^{-1/2}$.

Suppose the exposed classes all pass at a point where some class fails. Add a sufficiently small positive common shift, then perturb to strictly decreasing positive entries with generic gaps. All exposed classes are now positive definite and a negative quadratic form persists. Increase the shift until all classes first pass. Exactly one class is singular there, with corank one. A small decrease makes this class fail alone, so it is exposed, a contradiction. Conversely each exposed class is compulsory. This proves the first assertion of Theorem A. The same proof on the positive orthant works without ordering and exposes every class there, since some class fails (put a sufficiently large entry off the diagonal) and permutation of the input indices acts transitively.

Each exposed class contributes a boundary patch at strictly positive entries, strictly ordered when that restriction applies. Start at its strict witness with generic gaps and increase the common shift to its last root. All other classes remain positive definite and all other eigenvalues of the selected matrix are positive. The root is simple and varies continuously over an open set of gaps. On this patch the selected determinant vanishes and the domain inequalities are strict.

\textbf{Divisibility on a patch.} If a nonzero polynomial $P$ vanishes throughout such a patch then $p_\pi$ divides $P$. Otherwise the resultant with respect to $t$ would be nonzero and vanish on an open set of gaps. This is impossible. For a trace-one description first homogenize in the trace, so the entire positive cone over the trace-one patch is covered. In particular a finite family of polynomial signs deciding membership must have a product divisible by every exposed determinant. Discard polynomials that vanish identically on the affine domain before homogenization. At a relative boundary point at least one remaining sign must be zero, since otherwise all signs are locally constant.

For a family of affine matrix tests, compress any common zero directions \textbf{in each pencil separately}. Indeed at an interior point of the feasible set a kernel vector has quadratic form zero. That affine scalar function is nonnegative in a neighborhood and hence identically zero on the input affine space. Positive semidefiniteness in the neighborhood implies that the pencil annihilates the vector there and thus everywhere. After compression each determinant is nonzero at the chosen point. Homogenize the pencils in the trace. At a relative boundary point at least one determinant must vanish, since strict positivity is open. Their product is therefore divisible by the product of all the exposed determinants. Comparing degrees gives the lower bounds $dN_d$ and $dK_d$. Using the corresponding lists attains both. For an arbitrary Boolean combination, a pencil need not be positive semidefinite throughout the feasible set. Instead take its maximum rank $r$ on the input affine space and pick a nonzero principal minor of order $r$ at a point attaining that rank. Such a minor exists since the corresponding characteristic coefficient is the product of the nonzero eigenvalues up to sign. Discard constant zero pencils. Wherever the chosen minor is nonzero, the rank is locally constant and the inertia is locally constant by continuity. Thus the product of these chosen minors must vanish on the boundary. Their degrees after homogenization are at most the respective matrix orders. This gives exactly the same lower bound, and the argument applies to the matrix domain in \S{}6 as well.

This is the algebraic boundary method for spectrahedra, compare \href{https://arxiv.org/abs/1506.07699}{Kummer}. The eight-class upper bound in Part I and eight strict witnesses in Part II give the stated value for $d=4$.

\section{Product orders give the upper bound}

For any real vector $x$ the quadratic form is $2\sum_{i\le j}\lambda_{\pi(i,j)}x_i x_j$. If a form is negative we may perturb $x$ to make the products distinct and nonzero. Rearrangement gives the minimum by pairing the largest entry with the least product, and so on. For each of at most $2^{d-1}$ sign patterns up to overall negation, put $t_i=\log |x_i|$. The order is constant on each region cut out by at most $m$ hyperplanes
\[
 t_i+t_j=t_k+t_l
\]
in the $(d-1)$-dimensional quotient by translations. In dimension $s$ the number of regions cut out by $m$ hyperplanes is at most $\sum_{r=0}^s\binom mr$, by adding hyperplanes one at a time and counting the induced regions on each new one. All realized strict signed orders together are closed under relabelling and each orbit has size $d!$ because the diagonal ranks distinguish all coordinates. This proves the upper bound.

\section{Exposing a large family of orders}

Fix any realizable strict order of the $\binom{p+1}2$ products $u_i u_j$, $i\le j$, of positive numbers, up to permutation of their $p=d-2\ge3$ coordinates. We will realize it inside a compulsory test.

\subsection*{Balancing two groups}

We may take the $u_i$ in an open set where, writing $S=\sum u_i$ and $A=\sum u_i^2$,
\[
 A<S^2<2A .
\]
Indeed, taking a large common positive power preserves the order and makes the largest entry dominant. There are distinct positive numbers $v_1,v_2$ with sum $S$ and sum of squares $A$. They have product $P=\sum_{i<j}u_i u_j$ and discriminant $2A-S^2$.

Choose the $u_i$ generically there so that two distinct monomials of degree at most four in all $u_i,v_j$ never have the same value. To justify this, in the rational function field of the $u_i$ the discriminant is not a square. Its quadratic form has rank $p$ since its eigenvalues are $2$ and $2-p$ with multiplicities $p-1$ and one. In particular it is an irreducible quadratic over $\mathbb C$ for $p\ge3$. Conjugation of the quadratic extension interchanges $v_1,v_2$. An identity $u^\alpha v_1^b v_2^c=1$ for integer exponents would give $(v_1/v_2)^{b-c}=1$, forcing $b=c$ by positivity and distinctness on the open set. But $u^\alpha P^b=1$ now forces $b=0$ since the nonmonomial $P$ has a factor other than the variables. Thus $\alpha=0$. For each forbidden equality take the field norm of the nonzero difference of monomials. Its zero set is proper, so the finitely many exceptions can be avoided.

\subsection*{A common feasible point}

On the upper triangle start with all entries one and add the $2p$ positive increments
\[
 B_{ij}=u_i v_j/A\quad(1\le i\le p,\ 1\le j\le2)
\]
at the cross positions of the two groups. Double the diagonal as usual. All increments are distinct and $\|B\|_F=1$. This multiset passes every test. Indeed for any placement and real $z$ drop all nonnegative incremental terms, and denote by $C$ the array of increments across the positive and negative supports of $z$, using zeros for missing entries. Let $a,b$ be the positive magnitudes on those two supports. Then
\[
 z^TMz\ \ge\ \|z\|^2+(\textstyle\sum z_i)^2-2a^TCb
 \ \ge\ \|a\|^2+\|b\|^2-2\|a\|\|b\|\ \ge0.
\]
The displayed placement gives equality at $x=(u,-v)$ since $\sum x_i=0$ and $B=uv^T/A$. For equality at any nonzero vector, both supports must be nonempty, all increments must be across them since $\|C\|_F=1$, and equality in Frobenius Cauchy--Schwarz requires $C$ proportional to $ab^T$. Every position in the rectangle is therefore occupied.

\subsection*{Rigidity of the rectangle}

If the rectangle is $r\times s$ then $rs=2p$ and $r+s\le p+2$, so both dimensions exceed one. Each rectangle identity $C_{ij}C_{kl}=C_{il}C_{kj}$ forces equality of the multisets of the two $u$ indices on both sides and likewise for the $v$ indices, by the generic choice. For either projection to one of these indices, replace the index by its standard unit vector. The resulting table has zero alternating sum on every two-by-two square. If two rows differ somewhere, their nonzero difference is constant across columns, and a nonzero difference of unit vectors determines both. These two rows are constant and so is every row by subtraction from the first. Otherwise all rows are identical. Thus each index depends only on the row or only on the column. They must depend on opposite axes since all $2p$ pairs are distinct, and along those axes each runs bijectively through its indices.

Consequently, up to simultaneous permutation, the cross placement is forced, all $p+2$ vertices occur, and the kernel is exactly the line through $x$. For the last assertion one can also see directly that the matrix before adding $\mathbf1\mathbf1^T$ is the identity with cross block $B$ and its transpose. Since $B$ has rank one and singular value one, the sole zero direction is $x$. The automorphism group of the placement is trivial, since the two side sizes differ and the cross values are distinct.

\subsection*{Splitting the equal entries}

Keep the cross increments fixed. At the remaining positions add $\eta$ times distinct positive coefficients, largest coefficient against the least positive product $x_i x_j$, and so on. The products here are all distinct. For small $\eta>0$ the cross entries remain strictly larger than all other entries. Finally add a common shift $c\eta$ to every spectral value before doubling diagonals.

For each originally singular class align its cross placement by a coordinate permutation. The derivative at zero of the form at $x$ is twice the sum of the assigned coefficients times their products, plus $c\,x^TQx$. Strict rearrangement gives a unique minimizing class. Since $x^TQx>0$, choose $c$ so its derivative is negative and every other derivative is positive. A positive derivative gives positive definiteness for small positive $\eta$ by taking the Schur complement on the orthogonal complement of the simple kernel. A negative derivative gives a negative value at $x$. All previously positive definite classes stay positive definite by finiteness. The spectrum is now strict, positive and can be normalized. This exposes the selected class.

The $2p$ largest spectral values (ranks 1 through $2p$) of the selected label identify the complete bipartite cross pattern, hence its side of size $p$. The relative ranks of the entries on that side recover the chosen order up to coordinate permutation. Different input orders therefore supply inequivalent compulsory tests.

\section{Counting orders}

\textbf{Precedent for the count.} For $t_i=\log u_i$, ordering the off-diagonal products amounts to ordering midpoints $(t_i+t_j)/2$ with $i<j$. The bounds for midpoint arrangements in \href{https://www.keisu.t.u-tokyo.ac.jp/data/2010/METR10-07.pdf\#page=10}{Kamiya, Takemura and Tokushige, Theorem 4} already give logarithmic order $2p\log p+O(p)$ for the count up to relabelling. Including squares refines these chambers. Section 4 is needed to make the orders compulsory as matrix tests. We give the finite bound directly.

There is one starting order on one positive variable. At a generic point of each strict labelled order on $j$ variables, insert a new positive variable $y$. As $y$ increases the new products cross old ones at least at the following distinct values.
\par\noindent\textcolor{sea}{\textbullet}\enspace $u_i$, giving $j$ possibilities.
\par\noindent\textcolor{sea}{\textbullet}\enspace $\sqrt{u_i u_h}$ for $i<h$, giving $\binom j2$.
\par\noindent\textcolor{sea}{\textbullet}\enspace $u_i u_h/u_k$ for $i\le h$, $k\notin\{i,h\}$, giving $j(j-1)+\binom j2(j-2)$.

They are distinct for generic choices by their different exponent vectors. At each threshold a strict comparison changes direction permanently, so the intervals yield at least $1+(j^3+j)/2$ distinct extensions. The old order is retained on restriction. Divide the product of these factors by $p!$ to forget labels. This proves the lower bound of Theorem B. Taking logarithms, the lower bound gives $3\log((p-1)!)-\log(p!)-O(p)$, and the upper bound gives at most $(d-1)\log(em/(d-1))-\log(d!)+O(d)$. These have the asserted common leading order.

\section{Input in matrix entries}

Write
\[
 F(\lambda)=\prod_{[\pi]}p_\pi(\lambda)
\]
over \textbf{all} $K_d$ classes, without ordering. This polynomial is symmetric and homogeneous of degree $dK_d$. Hence $f(X)=F(\lambda(X))$ is a homogeneous polynomial of the same degree in the real coordinates of a Hermitian $D\times D$ matrix. Indeed the elementary symmetric functions are characteristic coefficients. We now prove that $f$ is irreducible over $\mathbb C$.

Complexifying the real coordinates of a Hermitian matrix gives a generic complex matrix by an invertible linear change of variables. The polynomial is invariant under conjugation. Its finitely many irreducible factor lines are permuted by $\mathrm{GL}_D(\mathbb C)$, and continuity and connectedness force each line to be invariant. One can see connectedness by reducing matrices using elementary additions and invertible diagonal scalings, each joined to the identity. Every factor is homogeneous and its restriction to diagonal matrices is nonzero, since their product restricts to $F$. A positive-degree factor thus restricts to a nonconstant product of distinct $p_\pi$ up to a scalar. Permutation conjugation preserves its line. Transitivity on the irreducible factors of $F$ forces it to use them all. This proves irreducibility.

There is a smooth real boundary patch with $f=0$ in the positive definite cone. Take a simple-spectrum diagonal point with just one class singular and a simple shift root, as in \S{}2. The derivative along the identity is nonzero. In a neighborhood the eigenvalues vary continuously, the other tests stay positive definite and the selected test has at most one nonpositive eigenvalue. Hence the hypersurface there is in the boundary. Homogenize a given trace-one polynomial sign test as before. Its product vanishes on this patch and must be divisible by $f$, by the same resultant argument along the identity (the leading coefficient is $f(I)\ne0$). Irreducibility forces at least one individual polynomial to have degree at least $dK_d$. Compression and determinant multiplication give the corresponding lower bound for direct matrix descriptions. Equivalently one can obtain the latter bound just by restriction to diagonal inputs.

To attain the polynomial degree bound use the coefficients in $t$ of $f(X+tI)$. As a product of determinants shifted in the direction $Q>0$, this polynomial has only real roots and positive leading coefficient. All matrices pass precisely when all roots are nonpositive, equivalently when every coefficient is nonnegative. Each coefficient has degree at most $dK_d$ in the original input variables. This construction is finite and can be very large.

\section{What auxiliary variables permit}

The algebraic boundary and majorization methods have general precedents for real symmetric spectral sets in \href{https://arxiv.org/pdf/2001.04361\#page=9}{Sanyal and Saunderson, Proposition 2.8, Lemma 4.1 and Theorem 4.2}. Sections 6 and 7 give the factor argument and the lift here for Hermitian inputs, with the size count specialized to the compulsory tests.

Take an auxiliary ordered nonnegative vector $y$ of trace one that passes the $N_d$ tests. Require for $1\le k<D$ that
\[
 Z_k\succeq0,\qquad Z_k\succeq X-t_k I,\qquad
 k t_k+\operatorname{tr} Z_k\le\sum_{i=1}^k y_i ,
\]
using Hermitian matrices $Z_k$ and real numbers $t_k$. Minimizing the left side of the last inequality over the first two constraints gives the sum of the largest $k$ eigenvalues of $X$. In an eigenbasis of $X$, each diagonal entry of $Z_k$ is at least $\max(\lambda_i-t_k,0)$, and these bounds are attained simultaneously. Any $t_k$ between the $k$th and $(k+1)$st eigenvalues then attains the minimum.

Thus $y$ majorizes the spectrum of $X$. The set of passing vectors without ordering is convex and permutation invariant. For a direct proof that it contains all vectors majorized by $y$, take any linear functional on the ordered spectrum. Rearranging its coefficients in decreasing order can only increase its value. Summation by parts then bounds it above by its maximum on permutations of $y$. Separation gives membership in their convex hull. Conversely if $X$ passes, its ordered eigenvalues themselves serve as $y$. The sizes are $dN_d$ for the tests, $D$ scalar inequalities for ordering and nonnegativity, and $(D-1)(2D+1)$ for the partial sums. The trace equation can be eliminated by substitution. This first gives size $dN_d+D+(D-1)(2D+1)$. Three reductions give the asserted bound.

\par\noindent\textbf{1.}\enspace At $k=1$ and $D-1$ use $y_1I-X\succeq0$ and $X-y_DI\succeq0$ directly, the latter using trace equality. Since $D\ge3$ these are distinct endpoints.
\par\noindent\textbf{2.}\enspace For $2\le k\le D-2$ impose equality in the scalar partial-sum constraint. If there is slack $s\ge0$, add $(s/D)I$ to $Z_k$, preserving both semidefinite inequalities and absorbing the slack. Eliminate one real diagonal entry of each $Z_k$ by substitution.
\par\noindent\textbf{3.}\enspace The retained tests force $y_D\ge0$ without a scalar inequality. There is at least one exposed class by \S{}2. At its strict witness take a direction of strictly negative form and perturb it to have distinct nonzero products. Its minimizing assignment must still be in the exposed class, since all other classes pass strictly. The largest product is a square, so the smallest spectral entry occupies a diagonal position. Equivalence preserves that property. Thus any ordered vector passing this test has $2y_D\ge0$ by the corresponding diagonal entry. This argument is made at the witness before dropping the nonnegativity condition.

Counting the tests, ordering constraints, endpoints and middle blocks now gives
\[
 dN_d+(D-1)+2D+2D(D-3)=dN_d+2D^2-3D-1.
\]
This proves Theorem C, including the empty middle range for $D=3$.

\subsection*{Dimension four in numbers}

For $d=4$ one has $D=10$ and $K_4=151200$. Direct tests on ordered eigenvalues need total size 32. Direct tests on arbitrary unordered eigenvalues need 604800. For Hermitian matrix input the degree lower bound on at least one polynomial in a finite sign description is 604800, whereas the first lift has size 231. Replacing just the endpoints gives 209. Applying all three reductions gives \textbf{201}. For $d=5$ the corresponding upper bound is \textbf{869}. \texttt{check\_lift.py} checks the size arithmetic and the partial-sum identities on 635 integer examples. These are upper bounds, with no claim of optimality for lifts. The cost of sorting, the number of classes, the sum of matrix orders and the degree of a polynomial are different measures.

\division{Part IV}{Exactly 93 tests in dimension five}{FIVE DIMENSIONS}
Use the definitions and Theorem A of Part III. We prove
\[
 N_5=93.
\]
Consequently the exact minimum total order of a direct family of affine Hermitian positive semidefinite tests on the ordered trace-one simplex is \textbf{465}. We give both a finite list and rational separating data. No numerical optimizer is used in verification.

\section{Strict boundary points}

It suffices to cover every singular class at strictly decreasing positive spectra where all classes pass. Indeed add a small positive common shift to any alleged counterexample to a proposed list and make a small perturbation. The list then passes strictly and some class still fails. Increase the common shift until all pass for the first time. A singular class at this strict spectrum must be missing from the list.

For a real null vector $x\ne0$ at such a point, all products $x_i x_j$, $i\le j$, are distinct and nonzero. Otherwise exchange the two weights at equal products. The new matrix is positive semidefinite with zero form at $x$, so it also annihilates $x$. If $x_i=0$ exchange positions $ii,ij$ with $x_j\ne0$ to contradict the $i$th equation. When all coordinates are nonzero two different positions have different sets of incident indices. In a row belonging to just one of them the change is nonzero. This proves the assertion. The weights occur in strictly inverse order of the products by rearrangement.

Write the magnitudes as $a>b>c>d>e>0$ and take the first sign positive. Equal signs throughout cannot occur. A singleton sign must be at the largest magnitude. Swapping it from $u<a$ to $a$ replaces $-uv,av$ by $-av,uv$ for every other magnitude $v$, decreasing both after pairing them by order. Since all weights are positive this is impossible at a feasible zero. This leaves the pattern $+----$ and four patterns with two plus signs.

Among patterns with three plus signs only $+--++$ needs consideration. For each of $+++--,++-+-,++--+,+-++-,+-+-+$ flip the last positive sign. The remaining two positive magnitudes dominate the two negative magnitudes term by term in decreasing order. For each such pair $p>q$ and flipped magnitude $u$, the pair $pu,-qu$ becomes $-pu,qu$. It decreases strictly after matching by order. Reassigning the weights would make the quadratic form negative.

\section{A five-coordinate exchange inequality}

\textbf{Lemma.} In the remaining pattern $x=(a,-b,-c,d,e)^T$ one must have $ad<bc$.

\textbf{Proof.} Write the singular matrix as
\[
 M=\begin{pmatrix}
 2A&T&U&h&g\\
 T&2B&j&V&v\\
 U&j&2C&W&w\\
 h&V&W&2D&z\\
 g&v&w&z&2E
 \end{pmatrix}.
\]
The six weights across signs exceed every same-sign weight. In particular $v>w>E>z>g>h>A$, where $e^2$ and $de$ are the two smallest positive products. Also $U>V$, $U>W$, $U>v$, $T>V$, $D>C$, $D>j$ and $D>h$.

Suppose $ad>bc$, the equality case being excluded. Scale $d=1$, set $y=c-1$ and $r=(a-b)/y$. Then
\[
 r>b>c>1,\qquad 0<y<r-1,\qquad a=b+ry<r^2.
\]
Flip the sign of $e$ and exchange the weights $g,v$ and $w,z$ in the last column, reflecting the changes. The old form minus the new one is $2e[(v+g)(a-b)-(w+z)(c-1)]$. The new form is nonnegative, so
\[
 r\le\frac{w+z}{v+g}<\frac{2v}{v+g}<2,\qquad
 v+g>\frac{2h}{2-r}. \tag{1}
\]

The last row equation gives
\[
 2Ee=(v-g)b+(w-z)+(w-gr)y\ \ge\ v+w-g-z.
\]
Here $gr<w$ follows from (1) since $v>g$ and $z<w$. As $E<w$,
\[
 (w+z)e\ge z-g\ge (v+g)(r-1). \tag{2}
\]
For the first inequality use $(w+z)(2w-g-z)-2w(z-g)=(w-z)(2w+z+g)>0$. For the second use (1) and $v>w$.

Subtract the fourth row equation from the first to obtain
\[
 (2A-h)a=(2D-h)+(T-V)b+(U-W)c+(z-g)e.
\]
Thus $2D-h<h r^2$, using $A<h$. In particular $j-h<D-h<h(r^2-1)/2$. Add the third and fourth row equations to get
\[
 (w+z)e=[2C+W-r(U+h)]y+(j-h+V-U)b-2(D-C).
\]
Since $2C-h<h r^2$ and $U+h>v+h>2h/(2-r)$ by the strict inequality $v>rg/(2-r)>rh/(2-r)$ in (1), this implies
\[
 (w+z)e <
 h(r-1)\left[\max\left(0,r^2-\frac{2(r-1)}{2-r}\right)
                         +\frac{r(r+1)}2\right]. \tag{3}
\]
Indeed the coefficient of $y$ is less than $hr^2-2h(r-1)/(2-r)$ and $y<r-1$, while $b<r$.

The bracket is at most $2/(2-r)$ for $1<r<2$. For the zero choice in the maximum, use $r(2-r)\le1$ and $r+1<3$. For the other choice the assertion reduces to $(3r+1)(2-r)\le4$, equivalent to $(3r-2)(r-1)\ge0$. Equations (3) and (1) now contradict (2). This proves the lemma.

\section{Producing the list without numerical tolerances}

Products with opposite signs could have equal absolute values. First perturb the magnitudes slightly to remove all such ties, preserving the strict signed order and the strict inequality of the lemma when applicable. The perturbed magnitudes are used only to identify the list, not as a new null vector.

To generate the unsigned orders put $t_i=\log|x_i|$ in decreasing order and $g_i=t_i-t_{i+1}>0$. Compare all fifteen sums $t_i+t_j$ including doubled terms. Comparisons with both indices ordered are automatic. In every other comparison the positions are $i<k\le l<j$ and the difference is
\[
 (t_i-t_k)-(t_l-t_j).
\]
In the four gaps this linear form has only coefficients $0,\pm1$.

Every strict order is represented by gaps in $\{1,\ldots,16\}^4$. Indeed scale a realization until every signed comparison with nonautomatic order and every gap is at least one. The resulting closed polyhedron has a vertex, for example by minimizing the sum of the positive gaps and taking a vertex of the compact minimizing face. Four independent active rows give a square system with right-hand side all ones. By Cramer's rule, multiplying the solution by the absolute determinant gives positive integer coordinates bounded by 16, since each row of each replaced matrix has norm at most two. Positive scaling preserves all comparisons.

The unsigned count has a prior interpretation. A wall $t_i+t_j=t_k+t_l$ is equivalently $t_i-t_k=t_l-t_j$. Thus the strict types are the order types of distances on a five-mark Golomb ruler, including comparisons between adjacent intervals. See \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v19i3p42/pdf/\#page=11}{Beck, Bogart and Pham, p. 11} and \href{https://njohnston.ca/2014/02/counting-the-possible-orderings-of-pairwise-multiplication/}{Johnston's account of pairwise multiplication}. The latter discusses ordinary PPT. The doubled diagonal here comes from the symmetric-subspace criterion. After adjoining signs up to global negation we find 444 codes including 114 all-same-sign orders. The remaining 330 agree with \href{https://arxiv.org/pdf/2108.10405\#page=13}{Champagne et al., p. 13}. Our reduction from those candidates uses the strict boundary and exchange arguments above.

The \texttt{verify5.py} obtains 114 unsigned orders, sorts negative products by reversed magnitude order and positive ones by increasing magnitude, applies the lemma and removes duplicate lists. The six resulting counts are as follows.

\begin{center}\small\renewcommand{\arraystretch}{1.13}
{\begin{tabular}{@{}cc@{}}\toprule
\textbf{Signs} & \textbf{Tests}\\\midrule
$+----$ & 10\\
$++---$ & 8\\
$+-+--$ & 26\\
$+--+-$ & 28\\
$+---+$ & 14\\
$+--++$ & 7\\\bottomrule
\end{tabular}}\end{center}

Every code is read in row-major upper-triangular order before doubling the diagonal, with ranks 1 through 15 encoded as hexadecimal digits 1 through F. Diagonal ranks fix the magnitude order, so inequivalent codes cannot be lost by this convention. This proves sufficiency.

\section{Necessity}

Each row of \texttt{witnesses5.tsv} gives a code and fifteen strictly decreasing positive integer weights. Divide by their sum if trace one is desired. The verifier independently regenerates the list and checks equality with the set of codes. At each spectrum it calculates the five leading principal minors for every one of the 93 tests by fraction-free elimination, checking each division. All first four minors are positive. Only the designated determinant is negative, while all 92 competing determinants are positive. Thus every row is necessary within this list.

For necessity against \textbf{arbitrary} fixed lists, increase the common shift from one of these spectra until its designated test first passes. All 92 others are then positive definite. By sufficiency every class passes and by \S\S{}1--3 every singular class is represented in the list. Hence precisely the designated class is singular among all inequivalent classes. A sufficiently small decrease preserves positive definiteness of all the others by finiteness and violates the designated class. This supplies the exposure required by Theorem A, without enumerating $15!/5!$ classes. The spectra in \texttt{witnesses5.tsv} are used only for the 93-way comparisons.

An independent \texttt{check5.py} enumerates active systems via three-by-three cofactors and expands all 43,245 principal determinants directly by permutations. The initial searches used approximate eigenvalue gaps. The retained data and the proof require only the integer calculations above.

\section{A separate lower bound using all order types}

The second data set \texttt{all5.tsv} has the same 93 designated codes and its own strictly decreasing positive integer spectra. For each row \texttt{allclasses.py} checks that the target determinant is negative. It tests every other one of the 444 codes and the 14 exchanges of consecutive ranks of the target, removing duplicates. All 42,232 competing matrices over the 93 rows are positive definite by the leading principal minors. A single exchange cannot give an equivalent target. A nonidentity permutation moves at least two diagonal positions and at least one off-diagonal position. Distinct normalized targets are inequivalent since the diagonal ranks fix the coordinate order.

Fix a row and take a unit real vector with nonzero coordinates and distinct absolute products. Relabel by decreasing absolute value and fix the global sign. For its quadratic form the minimizing rank assignment matches ranks $1,\ldots,15$ to products in increasing signed order. This gives one of the 444 codes. If this code differs from the target, its positive definite matrix gives a positive lower bound on \textbf{every} assigned form in this direction. If the minimizing code is the target, start from any inequivalent assignment and reach the minimizer by exchanging inverted consecutive ranks. Such an inversion always exists in the unsorted inverse permutation, and each exchange decreases the form by strict rearrangement. The last assignment before the minimizer is one of the 14 tested exchanges. Its form bounds the starting form from below.

The minimum of the smallest eigenvalues of the finite set of positive definite competitors in this row is strictly positive. It is independent of the direction, including its coordinate relabelling. By density and continuity this bound holds for every unit direction for every inequivalent assignment, including all ties. This exhibits each target alone failing among all $15!/5!=10{,}897{,}286{,}400$ classes. The argument for necessity needs neither the exchange lemma of \S{}2 nor the sufficiency assertion of \S{}3.

For a further independent check, \texttt{audit\_five.py} enumerates chambers by eliminating variables in strict linear inequalities (Fourier--Motzkin) for the 15 interior walls of the four positive gaps. It obtains 114 unsigned regions and 444 signed codes. Applying the analytic exclusions gives 93. On the second data set it includes \textbf{all 105} single transpositions per target and uses subset recursion for the coefficients of $\det(I+tM)$. After deduplication within rows it finds 50,689 positive definite competitors and 93 negative target determinants. For real symmetric $M$, all coefficients through degree five are strictly positive precisely for positive definiteness. A negative eigenvalue would give a positive root, and a zero eigenvalue would kill the top coefficient. The converse follows by multiplication of the five linear factors. This check still uses the mathematical exclusions for the upper bound.

\section{The minimum list in dimension five}
The 93 codes below can be used directly. Sort the spectrum in decreasing order, allowing ties. Read each column from top to bottom. For each code place the indicated ranks in positions
\[
11,\ 12,\ 13,\ 14,\ 15,\ 22,\ 23,\ 24,\ 25,\ 33,\ 34,\ 35,\ 44,\ 45,\ 55.
\]
The digits A through F stand for 10 through 15. Double the diagonal entries and reflect the matrix across its diagonal. The spectrum passes precisely when all 93 matrices are positive semidefinite.

\begin{center}\small\ttfamily\renewcommand{\arraystretch}{1.025}
\begin{tabular*}{0.95\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
F1234EDB8CA7965 & F12BAED35C46987 & F1D24E3CBA56987\\
F1234EDB9CA7865 & F12C3ED4AB59867 & F1D25E3C9B46A87\\
F1234EDB9CA8765 & F12C3ED4BA59867 & F1D34E2BAC56987\\
F1234EDBAC98765 & F12C4ED3AB58967 & F1D34E2CAB56987\\
F1234EDC8BA7965 & F12C4ED3AB59867 & F1D34E2CBA56987\\
F1234EDC9BA7865 & F12C4ED3BA58967 & F1D35E2B9C46A87\\
F1234EDCAB97865 & F12C4ED3BA59867 & F1D35E2BAC46987\\
F1234EDCAB98765 & F12C5ED39B48A67 & F1D35E2C9B46A87\\
F1234EDCBA97865 & F12C5ED3AB48967 & F1D35E2CAB46987\\
F1234EDCBA98765 & F12C9ED35B46A87 & F1E23D4B9C56A87\\
F1238EDB4CA5967 & F12CAED34B56987 & F1E23D4BAC56987\\
F1238EDC4BA5967 & F12CAED35B46987 & F1E23D4C9B56A87\\
F1239EDB4CA5867 & F12CBED34A56987 & F1E23D4CAB56987\\
F1239EDC4BA5867 & F12D3EC4AB58967 & F1E23D4CBA56987\\
F123AEDB4C95867 & F12D3EC4AB59867 & F1E24D3B9C56A87\\
F123AEDC4B95867 & F12D3EC4BA58967 & F1E24D3BAC56987\\
F123BEDA4C95867 & F12D3EC4BA59867 & F1E24D3C9B56A87\\
F123BEDC4A95867 & F12D4EC39B58A67 & F1E24D3CAB56987\\
F123CEDA4B95867 & F12D4EC3AB58967 & F1E25D3B9C46A87\\
F123CEDB4A95867 & F12D4EC3BA58967 & F1E25D3C9B46A87\\
F123DECA4B95867 & F12D5EC39B48A67 & F1E34D2BAC56987\\
F123DECB4A95867 & F12E3DC49B58A67 & F1E35D2B9C46A87\\
F123EDCA4B95867 & F12E3DC4AB58967 & F1E35D2BAC46987\\
F123EDCB4A95867 & F12E3DC4AB59867 & FE123D456CB9A87\\
F12B3ED4AC59867 & F12E3DC4BA58967 & FE123D456CBA987\\
F12B4ED3AC59867 & F12E3DC4BA59867 & FE124D356CB9A87\\
F12B5ED39C48A67 & F12E4DC39B58A67 & FE124D356CBA987\\
F12B5ED3AC48967 & F12E5DC39B48A67 & FE125D346CB9A87\\
F12B5ED3AC49867 & F1D23E4CBA56987 & FE134D256CBA987\\
F12B9ED35C46A87 & F1D24E3C9B56A87 & FE135D246CB9A87\\
F12BAED34C56987 & F1D24E3CAB56987 & FE135D246CBA987\\
\bottomrule
\end{tabular*}
\end{center}

\division{Appendix}{Reproducing the finite checks}{REPRODUCTION AND REFERENCES}
Extract the source archive and change to \texttt{anc/}. Run each command with Python 3.11 or later, using the standard library and leaving assertions enabled. All data files are tab-separated, with one record per line and no header. File names in the text refer to this directory.

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Command} & \textbf{Scope of the computation}\\\midrule
\texttt{python verify.py} & Four-dimensional counterexample, fourteen orders, two determinant identities and four exchanges.\\
\texttt{python minimality.py} & All 151,200 inequivalent classes at each of eight strict spectra.\\
\texttt{python small\_check.py} & All 64 matrices in the comparison of the eight small witnesses.\\
\texttt{python verify5.py} & Product orders, the reduced list and 8,649 matrices for the first set of five-dimensional witnesses.\\
\texttt{python check5.py} & Active systems and a separate permutation expansion of 43,245 leading principal minors.\\
\texttt{python allclasses.py} & Signed orders and adjacent rank exchanges for the second set of witnesses. Uses primitives from \texttt{verify5.py}.\\
\texttt{python audit\_five.py} & Elimination of inequalities, all single transpositions, 50,689 positive definite competitors and 93 negative target determinants.\\
\texttt{python check\_lift.py} & Size arithmetic and partial-sum tests on 635 pairs of ordered integer spectra.\\
\bottomrule
\end{tabularx}\end{center}

\lead{Data for dimension four.} Each row of \texttt{orders4.tsv} contains the label and ten rank indices in Part I, Section 2. In \texttt{witnesses4.tsv} the first four fields are the code, comma-separated seed, $A$ and $B$ of Part II, Section 1. The seven remaining fields are the label, $v$, determinant and four minima in Section 2 of that part. The exhaustive verifier stores its seeds independently.

\lead{Data for dimension five.} Both \texttt{witnesses5.tsv} and \texttt{all5.tsv} contain a hexadecimal code and fifteen integer weights per row. The former checks the comparison within the reduced list. The latter tests necessity among all classes through the rearrangement argument in Part IV, Section 5. No enumeration of ten billion determinants is required. The programs rely on the analytic arguments for sufficiency and do not verify the general theorems formally.

\section*{References}
\small
\refentry{[CJMP]}{G. Champagne, N. Johnston, M. MacDonald and L. Pipes. \href{https://doi.org/10.1016/j.laa.2022.05.004}{Spectral properties of symmetric quantum states and symmetric entanglement witnesses}. \emph{Linear Algebra and its Applications} 649 (2022), 273--300. Page numbers refer to \href{https://arxiv.org/abs/2108.10405}{arXiv:2108.10405}.}
\refentry{[BBP]}{M. Beck, T. Bogart and T. Pham. \href{https://www.combinatorics.org/ojs/index.php/eljc/article/view/v19i3p42}{Enumeration of Golomb rulers and acyclic orientations of mixed graphs}. \emph{Electronic Journal of Combinatorics} 19(3) (2012), P42.}
\refentry{[J]}{N. Johnston. \href{https://njohnston.ca/2014/02/counting-the-possible-orderings-of-pairwise-multiplication/}{Counting the possible orderings of pairwise multiplication} (2014).}
\refentry{[KTT]}{H. Kamiya, A. Takemura and H. Tokushige. \href{https://www.keisu.t.u-tokyo.ac.jp/data/2010/METR10-07.pdf}{Application of arrangement theory to unfolding models}. Technical report METR 2010--07, University of Tokyo (2010).}
\refentry{[K]}{M. Kummer. \href{https://arxiv.org/abs/1506.07699}{Two results on the size of spectrahedral descriptions}. arXiv:1506.07699 (2015).}
\refentry{[SS]}{R. Sanyal and J. Saunderson. \href{https://arxiv.org/abs/2001.04361}{Spectral polyhedra}. arXiv:2001.04361v2 (2022).}
\end{document}